\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.06in,textheight=8.90in,centering,headsep=15pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Zihao Wang},pdftitle={Rigidity of weakly stable minimal hypersurfaces in five-manifolds},
 pdfsubject={Differential geometry},pdfkeywords={Minimal hypersurfaces, weak stability, Ricci curvature, heat kernel, entropy}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\Scal}{Scal}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diver}{div}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\Vol}{Vol}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\dmu}{\mathrm{d}\mu}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\bp}{\partial_t-\Delta}
\newcommand{\Pp}{\mathcal P}
\newcommand{\F}{\mathcal F}
\newcommand{\E}{\mathbb E}

\newcommand{\mi}{\mathsf I}
\newcommand{\Mcov}{\mathcal M}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\title[Weakly stable minimal hypersurfaces in dimension five]{Rigidity of weakly stable minimal\\ hypersurfaces in five-manifolds}
\author{Zihao Wang}
\date{December 12, 2026}
\subjclass[2020]{Primary 53C42. Secondary 53C21, 58J35}
\keywords{Stable minimal hypersurfaces, intermediate Ricci curvature, heat kernel, entropy, spectral curvature bounds}
\begin{abstract}
We prove that a complete noncompact two-sided weakly stable minimal
hypersurface in a complete five-manifold with nonnegative third
intermediate Ricci curvature and uniformly positive scalar curvature
is totally geodesic and has zero normal Ricci curvature.
No bounded geometry or properness assumption is required.
The conclusion holds for weak $\delta$-stability with $\delta>3/4$,
and the scalar lower bound need only hold along the immersion
outside a set of finite intrinsic volume.
We first rule out finite volume using ambient distance functions.
The main analytic step is a rigidity theorem on four-manifolds
where the negative part of Ricci curvature is controlled by a stable
potential. We use entropy estimates in both variables of the heat
kernel and two successive time integrals of the heat flow.
\end{abstract}
\maketitle

\section{Introduction}

Chodosh \cite[Section~13, Question~(1)]{Chodosh} asks whether a complete
two-sided stable minimal hypersurface in a five-manifold of bounded
geometry with nonnegative sectional curvature and uniformly positive
scalar curvature must be totally geodesic with vanishing normal Ricci
curvature. The hypersurface has dimension four. A quadratic upper bound
on its intrinsic ball volumes would settle the question by a logarithmic
cutoff in the stability inequality. The Gauss equation, however, permits
negative intrinsic Ricci curvature. We prove the rigidity directly by
controlling the large-time entropy of an intrinsic heat flow.

\subsection{Geometric statements}
All manifolds are smooth, connected and without boundary.
We give the domain of an immersion its induced metric $g$. We write
$d_M$, $B_R^M(x)$ and $\mu$ for intrinsic distance, the open ball of
radius $R$ about $x$, and Riemannian volume. We omit $M$ when clear
and write $B_R$ for a ball about a fixed origin $o$. We use the metric
gradient $\nabla$, $\Delta=\diver\nabla$ and real test functions
$C_c^\infty(M)=C_c^\infty(M,\R)$. Our curvature convention gives
$\sec=1$ on the unit sphere and $\Scal=2\sum_{i<j}\sec(e_i,e_j)$
in an orthonormal basis.

We write $\Ric_3^X\ge0$
if, for every orthonormal four-frame $(v,e_1,e_2,e_3)$ in $TX$,
\[
 \sum_{i=1}^3\sec_X(v,e_i)\ge0 .
\]
In dimension five the sum over the four triples of an orthonormal
basis of $v^\perp$ is $3\Ric_X(v,v)$, so $\Ric_X\ge0$.
An immersion $\iota:M^4\to X^5$ is two-sided if it admits a global
unit normal $\nu$. We use the second fundamental form
$\mathrm{II}(v,w)=(\nabla^X_v\dd\iota(w))^\perp$ and define
$\ip{Av}{w}=\ip{\mathrm{II}(v,w)}{\nu}$. Minimality means $\tr A=0$.
We write $|A|$ for the Hilbert--Schmidt norm. For $\delta>0$ put
\[
 q=\delta\big(|A|^2+\Ric_X(\nu,\nu)\big),\qquad
 Q(\phi)=\int_M\big(|\nabla\phi|^2-q\phi^2\big)\,\dmu .
\]
We call the immersion \emph{$\delta$-stable} if $Q(\phi)\ge0$ for all
$\phi\in C_c^\infty(M)$, and \emph{weakly $\delta$-stable} if this
holds for all such $\phi$ with $\int_M\phi\,\dmu=0$. At $\delta=1$
we omit the parameter. In the weak condition the integral is taken on
the domain of the immersion, with multiplicity. We impose no
properness, injectivity radius bound or upper curvature bound.
The parameter $3/4$ below comes from the largest possible ratio of the
squared operator norm to the squared Hilbert--Schmidt norm of a
nonzero trace-free symmetric endomorphism in dimension four.

\begin{theorem}\label{thm:main}
Let $X^5$ be complete with $\Ric_3^X\ge0$. Let $\iota:M^4\to X^5$
be a complete, noncompact, two-sided minimal immersion which is weakly
$\delta$-stable for some $\delta>3/4$. Assume there exist $\kappa>0$
and a measurable set $E\subset M$ with $\mu(E)<\infty$ such that
\[
 \Scal_X\circ\iota\ge\kappa \qquad\text{on } M\setminus E .
\]
Then
\[
 A\equiv0,\qquad \Ric_X(\nu,\nu)\equiv0,\qquad \Ric_M\ge0 .
\]
\end{theorem}

Under full $\delta$-stability one may allow compact $M$ and require
$\Ric_3^X\ge0$ only at points of the image. In particular the following
case answers the question above.

\begin{corollary}\label{cor:original}
Suppose $X^5$ is complete, $\sec_X\ge0$ and $\Scal_X\ge\kappa>0$.
Every complete two-sided stable minimal immersion $M^4\to X^5$
is totally geodesic with zero normal Ricci curvature. The same holds
under weak stability when $M$ is noncompact.
\end{corollary}

We call $M$ parabolic if every compact $K\subset M$ has zero
capacity, i.e., the infimum of $\int_M|\nabla\phi|^2\,\dmu$ over
$\phi\in C_c^\infty(M)$ equal to one near $K$ vanishes.

\begin{corollary}\label{cor:growth}
Under the hypotheses of Theorem~\ref{thm:main}, $M$ is parabolic and
there is a constant $C$ such that $\Vol B_R^M(x)\le CR^2$ for every
$x\in M$ and $R>0$.
\end{corollary}

\begin{proof}
After rigidity, the Gauss equation gives
$\Scal_M=\Scal_X\circ\iota$ and $\Ric_M\ge0$.
Since $\{\Scal_M<\kappa\}\subset E$ has finite volume,
Qin \cite[Theorem~1.1]{Qin} gives the volume bound.
For $R>2$ take a cutoff equal to one on $B_R^M(x)$, zero outside
$B_{R^2}^M(x)$, and affine in the logarithm of the distance in between.
On each dyadic annulus of inner radius $s$ the energy is at most
$\mu(B_{2s}^M(x))/(s\log R)^2\le 4C/(\log R)^2$. Summing over
$O(\log R)$ annuli gives $O(1/\log R)$. Smooth approximation away
from a fixed compact set inside $B_R^M(x)$ gives the assertion.
\end{proof}

The noncompactness qualification for weak stability is essential.
On the equator $\mathbb S^4\subset\mathbb S^5$ of the unit sphere
the first positive eigenvalue of $-\Delta$ is $4$, equal to the Jacobi
potential, so the equator is weakly stable but $\Ric_X(\nu,\nu)=4$.
At the level of curvature tensors the weakening of sectional curvature
is strict. For a unit simple bivector $\omega$ in dimension five, the
operator $\mathrm{Id}-2\omega\otimes\omega$ satisfies the first Bianchi
identity since $\omega\wedge\omega=0$. It has sectional curvature $-1$
on the plane of $\omega$, while each sum defining $\Ric_3$ is at least
$3-2=1$ by Bessel's inequality.

\subsection{An intrinsic theorem}
Unless otherwise specified, integrals are over $M$ with respect to
$\mu$. We write $\mathbf1_E$ for the indicator of $E$ and use
$0\log 0=0$. All logarithms are natural.

\begin{theorem}\label{thm:analytic}
Let $(M^4,g)$ be complete. Suppose that a smooth function $q\ge0$
and a constant $0<c<1$ satisfy
\begin{equation*}\tag{S}\label{eq:stability}
 \int q\phi^2\le\int|\nabla\phi|^2,\qquad
 \Pp:=\Ric+cqg\ge0 .
\end{equation*}
Suppose also that for some $a,b\ge0$, $\kappa>0$ and measurable
$E\subset M$ of finite volume one has
\begin{equation*}\tag{R}\label{eq:scalar}
 \int\big[a|\nabla\phi|^2+(\Scal+b\mathbf1_E)\phi^2\big]
       \ge \kappa\int\phi^2 .
\end{equation*}
The tensor inequality in (S) is pointwise. Both integral inequalities
are required for every $\phi\in C_c^\infty(M)$.
Then $q\equiv0$.
\end{theorem}

\begin{proof}[Deduction of Theorem~\ref{thm:main} and Corollary~\ref{cor:original}]
For a noncompact weakly $\delta$-stable immersion,
Proposition~\ref{prop:infinite} and Lemma~\ref{lem:mean-zero} below give
full $\delta$-stability. From this point on we only use the curvature
assumption along the immersion. In the compact, fully stable case
one may simply test with $1$.

Put $r=\Ric_X(\nu,\nu)\ge0$. For a unit tangent vector $e$,
the Gauss equation and minimality give
\[
 \Ric_M(e,e)=\sum_{j=2}^4\sec_X(e,e_j)-|Ae|^2\ge-|Ae|^2,
 \qquad
 \Scal_M=\Scal_X\circ\iota-2r-|A|^2 ,
\]
where $(e,e_2,e_3,e_4)$ is orthonormal. The eigenvalues $\lambda_i$
of $A$ satisfy $\lambda_i^2=(\sum_{j\ne i}\lambda_j)^2
\le 3\sum_{j\ne i}\lambda_j^2$, so $|Ae|^2\le 3|A|^2/4$.
Equality is possible for the spectrum $(3,-1,-1,-1)$.
Thus (S) holds with $c=3/(4\delta)<1$. Since $\Scal_X\ge0$ on
the image, $\Scal_M+\kappa\mathbf1_E\ge\kappa-2q/\delta$.
Multiplying by $\phi^2$, integrating and using (S) gives (R) with
$a=2/\delta$ and $b=\kappa$.
Theorem~\ref{thm:analytic} gives $q=0$, which proves all claims.
\end{proof}

\subsection{Background and outline}
In ambient dimension four, Chodosh, Li and Stryker \cite{CLS}
proved the rigidity theorem under weakly bounded geometry.
Hong and Wang \cite{HW} removed the geometry bound in that dimension.
In dimension five Hong and Yan \cite[Definition~1.3 and Theorem~1.8]{HY} assumed weakly
bounded geometry, $\Ric_3^X\ge0$ and a uniformly positive $k$-triRic
lower bound for some $k\in[1,2]$. Their $k$-triRic at a point
is the infimum over orthonormal triples $(u,v,w)$ of
\[
 k\Ric_X(u,u)+\Ric_X(v,v)+\Ric_X(w,w)
 -\sec_X(u,v)-\sec_X(u,w)-\sec_X(v,w).
\]
For instance,
$\mathbb S^2\times\R^3$ has scalar curvature $2$ and nonnegative
sectional curvature, but its $k$-triRic vanishes on an orthonormal
triple tangent to the Euclidean factor.
The example in \cite[Appendix~B.3]{CLS} explains the dimensional
restriction in the original question. Mere positivity of the scalar
curvature is insufficient even in dimension five. Take the product of
the example in \cite[Theorem~1.2]{HW} with a line. Stability follows
by testing on each slice and integrating in the line variable. The
product ambient manifold has nonnegative sectional curvature and
positive scalar curvature, and the product hypersurface is not
totally geodesic.

The codimension-two volume estimate conjectured by Gromov has been
proved under nonnegative Ricci curvature and uniformly positive scalar
curvature by Ge \cite{Ge}, Antonelli \cite{Antonelli} and Kong and Zhu
\cite{KZ}. See also Koirala \cite{Koirala} and Qin \cite{Qin}.
These results do not apply directly to (S). In particular, even for a
stable immersion with nonnegative ambient sectional curvature, the
term $-|Ae|^2$ occurs in the intrinsic Ricci tensor.

Our proof uses Ge's heat-kernel covariance and entropy argument,
Koirala's use of exterior products, and Qin's control of the heat mass
of a set of finite volume. We work with finite partitions in the
terminal variable to justify differentiation and integration without
uniform local estimates at infinity. The main additional issues are the
negative part of Ricci curvature and the passage from a conditional
entropy bound to a bound for the entropy of a single evolving density.

After removing the mean constraint in Section~\ref{sec:weak}, we work
entirely on the four-manifold of Theorem~\ref{thm:analytic}.
Section~\ref{sec:endpoint} gives estimates in the terminal variable
from (S), including conservation of mass. In Sections~\ref{sec:source}
and~\ref{sec:average} we differentiate at the initial point. Assuming
$q$ is positive somewhere, take a probability density $\rho=\psi^2$
with $\psi\in C_c^\infty(\{q>0\})$ and write $W_t=P_t\rho$ for
its evolution by the heat semigroup. For the heat kernel
$H_t$ put $h_t(x)=-\int H_t(x,y)\log H_t(x,y)\,\dmu_y$.
The scalar bound leads to
\[
 \int W_T h_T\le\log T+C .
\]
This controls the differential entropy of the endpoint at time $2T$
given the position at time $T$. The midpoint can itself carry
information about the endpoint. Sections~\ref{sec:potentials}
and~\ref{sec:contraction} bound this extra term using two successive
time integrals of $W_t$. Specifically, for $h(W_T)=-\int W_T\log W_T$
we obtain
\[
 h(W_T)-\log T\le \tfrac9{10}\big(h(W_T)-\log T\big)+C .
\]
By Jensen this forces $\|W_T\|_2^2\ge C^{-1}/T$, contradicting the
time integrability implied by (S) and the choice of $\rho$.

\section{Removing the mean-zero constraint}\label{sec:weak}

We first address the volume of the immersion. The argument uses the
curvature condition throughout the ambient manifold, since it involves
geodesics leaving the hypersurface. Neither stability nor a scalar curvature
lower bound is needed for this step.
For earlier results on the volume of ends under bounded geometry
see Cheng, Cheung and Zhou \cite[Proposition~2.1]{CCZ}.
For the use of Busemann functions in the study of stable minimal
hypersurfaces see Li and Wang \cite{LW}.

\begin{proposition}\label{prop:infinite}
Let $\iota:M^4\to X^5$ be a minimal isometric immersion of a complete,
connected, noncompact manifold without boundary. If $X$ is complete and
has nonnegative third intermediate Ricci curvature everywhere, then
$\operatorname{Vol}(M)=\infty$.
\end{proposition}

\begin{proof}
We may take $X$ connected and write $V_p(s)=\operatorname{Vol}(B_s^M(p))$.
First suppose that $X$ is compact. For $p\in M$ put
$\rho=d_X(\iota(p),\cdot)\circ\iota$. Uniform normal coordinates on $X$
and minimality give
\[
 \Delta_M\rho^2\ge 8-C\rho^2 \quad\text{on }B_{s_0}^M(p)
\]
with $C$ and $s_0>0$ independent of $p$. Indeed, the ambient Hessian of
the squared distance there is $2g_X+O(\rho^2)$. Since $\rho\le d_M(p,\cdot)$
and $|\nabla \rho|\le1$ almost everywhere, integration over intrinsic balls
gives
\[
 (8-Cs^2)V_p(s)\le 2s V_p'(s)
 \qquad\text{for a.e. }0<s<s_0.
\]
Indeed, test with a cutoff decreasing linearly from one to zero on
the intrinsic annulus of radii $s,s+h$. The boundary term is bounded
by $2(s+h)(V_p(s+h)-V_p(s))/h$. Coarea gives local absolute continuity
of $V_p$ and we let $h\downarrow0$. Thus
$(\log(V_p(s)/s^4))'\ge-Cs/2$ almost everywhere. As $s\downarrow0$,
$V_p(s)/s^4$ tends to the volume $\omega_4$ of the Euclidean unit ball.
Integration gives $V_p(s)\ge\omega_4s^4e^{-Cs^2/4}$ for $0<s<s_0$.
In particular $V_p(s_0/2)$ has a uniform positive lower bound.
Infinitely many disjoint such balls lie along a ray in $M$.

Now suppose that $X$ is noncompact. For the ambient distance $r_z=d_X(z,\cdot)$,
at a smooth point and for every $k$-plane $E\perp\nabla r_z$ with $k=3,4$,
we have
\begin{equation}\label{eq:partial-distance}
 \operatorname{tr}_E\operatorname{Hess}_X r_z\le k/r_z .
\end{equation}
Indeed, let $\sigma:[0,\ell]\to X$ be the unit-speed minimizing segment
from $z$ and let $e_j$ be the parallel translates of an orthonormal
basis of $E$ at $\sigma(\ell)$. The Jacobi fields with endpoint values
$0,e_j(\ell)$ minimize the index form. Comparison with $(s/\ell)e_j(s)$
therefore gives
\[
 \operatorname{tr}_E\operatorname{Hess}_X r_z
 \le \frac{k}{\ell}-\int_0^\ell\frac{s^2}{\ell^2}
      \sum_{j=1}^k\sec_X(\dot\sigma(s),e_j(s))\,\dd s
 \le \frac{k}{\ell}.
\]
For $k=4$ the sum is nonnegative by summing the four inequalities
for triples. On an arbitrary four-plane $P$, choose a three-plane
$E\subset P\cap(\nabla r_z)^\perp$ and a unit vector orthogonal to $E$
in $P$. If its projection onto $(\nabla r_z)^\perp$ has length $a$, then
\[
 \operatorname{tr}_P\operatorname{Hess}_X r_z
 =(1-a^2)\operatorname{tr}_E\operatorname{Hess}_X r_z
 +a^2\operatorname{tr}_{(\nabla r_z)^\perp}\operatorname{Hess}_X r_z
 \le 4/r_z.
\]

Fix $p\in M$ and a unit-speed ray $\gamma$ in $X$ starting at $\iota(p)$.
Put $b_T=T-r_{\gamma(T)}\circ\iota$. The triangle inequality gives
$b_T\le b_{T'}$ for $T'\ge T$ and $|b_T(x)|\le d_M(p,x)$.
Since the functions are $1$-Lipschitz, convergence to their pointwise
limit $b$ is locally uniform. This limit is the restriction of the
Busemann function of $\gamma$. On each relatively compact open set
$U\subset M$ and for $T>C_U$ we claim
\[
 \Delta_M b_T\ge -4/(T-C_U),\qquad
 C_U=\sup_{x\in U}d_M(p,x).
\]
Indeed, $r_{\gamma(T)}(\iota(x))\ge T-C_U$ on $U$. At smooth points
the claim follows by minimality and the four-plane estimate. If
$\iota(x)$ is a cut point, move the pole $\gamma(T)$ a distance
$0<\varepsilon<T-C_U$ along a minimizing segment toward $\iota(x)$
to a point $z'$. This point lies in the interior of the reversed
minimizing segment, so by symmetry of the cut relation $r_{z'}$ is
smooth near $\iota(x)$. The triangle inequality makes
$T-\varepsilon-r_{z'}\circ\iota$ a lower support at $x$, with Laplacian
at least $-4/(T-C_U-\varepsilon)$. Taking arbitrarily small
$\varepsilon$ proves the claim in the barrier sense on $U$, hence
in distributions on $U$ by \cite[Appendix~A]{MMU} applied to $-b_T$.
Passing to the limit $T\to\infty$ against compactly supported tests in
$U$ and using the arbitrariness of $U$ gives $\Delta_M b\ge0$ on $M$.

Suppose that $\operatorname{Vol}(M)<\infty$. Take compactly supported
Lipschitz cutoffs $0\le\chi_R\le1$ equal to one on $B_R^M(p)$, with
$|\nabla\chi_R|\le2/R$. The positive distribution $\Delta_M b$ is a
Radon measure and
\[
 0\le\int_M\chi_R\,d(\Delta_M b)
 =-\int_M\langle\nabla\chi_R,\nabla b\rangle\,\dmu
 \le 2\operatorname{Vol}(M)/R.
\]
The testing identity follows by local smooth approximation in the
uniform and $W^{1,2}$ norms. The measure of each compact set is thus
zero on letting $R\to\infty$, so $b$ is harmonic. Testing its equation
with $\chi_R\arctan b$ gives
$\int_M\chi_R|\nabla b|^2/(1+b^2)\,\dmu\le\pi\operatorname{Vol}(M)/R$.
It follows that $b$ is constant, necessarily zero since $b(p)=0$.

Since $b_T\le b=0$, we have $r_{\gamma(T)}\circ\iota\ge T$ with equality at $p$.
This distance is smooth near $\iota(p)$ because $\gamma$ minimizes
beyond $T$ and the cut relation is symmetric. Its ambient gradient at
$\iota(p)$ is $-\xi$, where $\xi=\dot\gamma(0)$. At the minimum of
the restriction, $\xi$ is therefore normal to $M$. Write
$h_\xi(v,w)=\langle\mathrm{II}(v,w),\xi\rangle$ for the scalar second
fundamental form. At the minimum, for every three-plane $E\subset T_pM$,
\[
\begin{aligned}
 0&\le\operatorname{tr}_E\operatorname{Hess}_M(r_{\gamma(T)}\circ\iota)\\
  &=\operatorname{tr}_{d\iota(E)}\operatorname{Hess}_X r_{\gamma(T)}
   -\operatorname{tr}_E h_\xi
 \le 3/T-\operatorname{tr}_E h_\xi ,
\end{aligned}
\]
where we used \eqref{eq:partial-distance}. Taking $E=v^\perp$ for a unit
$v\in T_pM$ gives $-h_\xi(v,v)=\operatorname{tr}_E h_\xi\le3/T$
by minimality. Letting $T\to\infty$ gives $h_\xi(v,v)\ge0$.
Since $h_\xi$ has zero trace, it vanishes. The normal space has
dimension one, so $\mathrm{II}$ vanishes at $p$. The point
$p$ was arbitrary, so $M$ is totally geodesic.

The Gauss equation and the ambient three-plane condition now give
$\Ric_M\ge0$. This contradicts finite volume. Indeed, along an intrinsic
ray from $p$, the balls of radii $4^j$ centered at parameter values
$2\cdot4^j$, $j\ge0$, are pairwise disjoint. Tripling their radii yields
balls containing
$B_1^M(p)$, so each has volume at least $3^{-4}V_p(1)$ by Bishop--Gromov
comparison.
\end{proof}

Barbosa and B\'erard \cite[Theorem~3.10]{BB} compare the constrained
and unconstrained indices under additional assumptions on the potential
and volume growth. For the implication needed here, a choice of short
transition intervals avoids any upper growth assumption.

\begin{lemma}\label{lem:mean-zero}
Let $M$ be complete, connected and of infinite volume, and let $q\ge0$
be continuous. If
\[
 Q(\phi)=\int_M\bigl(|\nabla\phi|^2-q\phi^2\bigr)\,\dmu\ge0
\]
for all $\phi\in C_c^\infty(M)$ of integral zero, then the same inequality
holds for every $\phi\in C_c^\infty(M)$.
\end{lemma}

\begin{proof}
The hypothesis extends to compactly supported Lipschitz functions of
integral zero by smoothing on a fixed compact neighborhood and correcting
the integral with a fixed smooth bump of integral one.
Fix $p\in M$ and write $V(r)=\operatorname{Vol}(B_r^M(p))$. There are
arbitrarily large $r$ for which
\[
 h=V(r)^{-1/4},\qquad V(r+h)\le 2V(r).
\]
Otherwise the iteration $r_{j+1}=r_j+V(r_j)^{-1/4}$, started sufficiently
far out, would give $V(r_j)\ge2^jV(r_0)$, whereas
\[
 r_j-r_0\le V(r_0)^{-1/4}\sum_{i=0}^\infty 2^{-i/4}<\infty .
\]
By completeness all these balls lie in one compact closed ball of
finite volume, a contradiction.

For these radii take $\eta_r$ equal to one on $B_r^M(p)$, zero outside
$B_{r+h}^M(p)$, and linear in the distance between them. Set
$\psi_r=\eta_r/\int_M\eta_r\,\dmu$. Then $\|\psi_r\|_\infty\le1/V(r)$
and
\[
 \int_M|\nabla\psi_r|^2\,\dmu
 \le\frac{V(r+h)}{h^2V(r)^2}\le2V(r)^{-1/2}.
\]
For fixed $\phi\in C_c^\infty(M)$ put $m=\int_M\phi\,\dmu$.
Once $B_r^M(p)$ contains its support, $\psi_r$ is constant there.
Using $q\ge0$ gives
\[
 0\le Q(\phi-m\psi_r)
 \le Q(\phi)+\frac{2|m|}{V(r)}\int_M q|\phi|\,\dmu
       +2m^2V(r)^{-1/2}.
\]
Let $r$ tend to infinity through these radii.
\end{proof}

Together, Proposition~\ref{prop:infinite} and Lemma~\ref{lem:mean-zero}
remove the constraint for a two-sided weakly $\delta$-stable minimal immersion
in the setting of the proposition, since
$q=\delta(|A|^2+\Ric_X(\nu,\nu))\ge0$.

\section{Heat estimates in the terminal variable}\label{sec:endpoint}

Throughout this section we use only (S). Unsubscripted constants $C$
and $d$ are positive, may change from line to line and depend only on
$c$ in dimension four. We use $d(\cdot,\cdot)$ for distance.
Subscripts indicate additional dependencies, with the base point $o$
and the one-variable cutoff profiles fixed throughout. Local coordinate
radii may depend on the pole of the heat kernel.

\subsection{A weighted Bochner estimate}
For a positive smooth function $u$ set
\[
 f=\log u,\qquad U=\nabla f,\qquad Y=|U|^2,\qquad B=\Hess f,
 \qquad \Pp=\Ric+cqg .
\]
When $\partial_tu=\Delta u$, the Bochner identity and the product
rule give
\begin{equation}\label{ep:bochner}
 \partial_t f=\tr B+Y,\qquad
 (\bp)(uY)=-2u\bigl(|B|^2+\Ric(U,U)\bigr).
\end{equation}
We first control the negative term in $\Ric=\Pp-cqg$ at fixed time.

\begin{lemma}\label{lem:ep-weight}
Let $m\ge0$ have compact support and Lipschitz square root.
Write $D=\nabla\log m$ on $\{m>0\}$ and set $D=0$ elsewhere.
For some $d>0$ one has
\begin{equation}\label{ep:coercive}
\begin{aligned}
 \int mu\bigl(|B|^2-cqY\bigr)
 &\ge d\int mu\bigl(|B|^2+Y^2\bigr)\\
 &\quad-C\int mu\bigl\{\sqrt Y|D|(|B|+Y)+Y|D|^2\bigr\}.
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Apply (S) to $\sqrt{muY}$, a compactly supported Lipschitz function.
Such tests follow by $W^{1,2}$ approximation on a relatively compact
set, where $q$ is bounded. Almost everywhere,
$m|D|^2=4|\nabla\sqrt m|^2$, including on $\{m=0\}$ by locality of
weak derivatives. Thus the expansion
\[
 |\nabla\sqrt{muY}|^2
 =mu\left(|\nabla\sqrt Y|^2+\tfrac12\ip{\nabla Y}{D+U}
                +\tfrac Y4|D+U|^2\right)
\]
holds almost everywhere.
The identity
\begin{equation}\label{ep:zero}
 0=\int\diver(muYU)
   =\int mu\bigl(\ip{\nabla Y}{U}+Y\tr B+Y^2+Y\ip{D}{U}\bigr)
\end{equation}
eliminates the term $\ip{\nabla Y}{U}/2$ in the expanded energy.
We obtain
\[
 \int qmuY\le\int mu\left(
 |\nabla\sqrt Y|^2-\frac{Y}{2}\tr B-\frac{Y^2}{4}
 +\frac12\ip{\nabla Y}{D}+\frac{Y}{4}|D|^2\right).
\]
Use this bound on the left of \eqref{ep:coercive} and add
$-c/6$ times \eqref{ep:zero}. In an orthonormal frame with
$e_1=U/\sqrt Y$, put $b_{ij}=B(e_i,e_j)$. The terms independent of
$D$, after factoring out $mu$, are
\[
\begin{aligned}
 &(1-c)b_{11}^2+\sum_{i=2}^4(b_{ii}+cY/6)^2
       +\frac{c(1-c)}{12}Y^2\\
 &\hspace{15mm}+(2-c)\sum_{i=2}^4 b_{1i}^2
       +2\sum_{2\le i<j\le4} b_{ij}^2 .
\end{aligned}
\]
Here $|\nabla\sqrt Y|^2=\sum_j b_{1j}^2$ where $Y>0$.
On $\{U=0\}$ both $B$ and $\nabla\sqrt Y$ vanish almost everywhere
by locality of weak derivatives. The displayed quadratic form is
positive definite since $0<c<1$. The other terms satisfy the error
bound in \eqref{ep:coercive} by $|\nabla Y|\le2\sqrt Y|B|$.
\end{proof}

\subsection{Moment bounds and conservation of mass}
Let $H_t(x,y)$ be the minimal heat kernel. Write
$P_t F(x)=\int H_t(x,y)F(y)\,\dd\mu_y$ for its semigroup, allowing
extended values for nonnegative measurable $F$.
We use symmetry, the semigroup identity, positivity and the
sub-Markov property, as in \cite{Grigoryan}. In particular the mass
is at most one. Fix a probability density $\rho=\eta^2$ with
$\eta\in C_c^\infty(M)$ and put $W_t=P_t\rho$.
We consider either $u_t=H_t(x,\cdot)$ or $u_t=W_t$, and use the
subscript $t$ on these densities to denote the time slice. Define
\[
 I(u)=\int uY,\qquad L(u)=\int uY^2,\qquad
 N(u)=\int u(\partial_t\log u)^2 .
\]
Let $\zeta=\zeta_R$ be a Lipschitz cutoff, equal to one on $B_R(o)$,
zero off $B_{2R}(o)$, with $0\le\zeta\le1$ and $|\nabla\zeta|\le 2/R$.
Set $I_R(t)=\int\zeta^4u_tY$. With $m=\zeta^4$, the error in
\eqref{ep:coercive} is bounded by
\[
 \varepsilon\int\zeta^4u_t(|B|^2+Y^2)
       +C_\varepsilon\int u_t|\nabla\zeta|^4
\]
by Young's inequality. The same bound holds for the boundary term
from \eqref{ep:bochner}, since
$|\nabla(u_tY)|\le u_t(Y^{3/2}+2\sqrt Y|B|)$. It follows that
\begin{equation}\label{ep:local}
 I_R'(t)\le -d\int\zeta^4u_t
 \bigl(|B|^2+Y^2+\Pp(U,U)\bigr)+C\int u_t|\nabla\zeta|^4 .
\end{equation}
Since $\int\zeta^4u_t\le1$, Cauchy--Schwarz gives
$I_R^2\le\int\zeta^4u_tY^2$ and thus $I_R'\le-d I_R^2+CR^{-4}$.
For $\varepsilon>0$, the function
$1/[d(t-\varepsilon)]+\sqrt{C/d}\,R^{-2}$ is a supersolution for
$t>\varepsilon$. It diverges at $\varepsilon$ while $I_R$ is finite
and continuous there. Comparison followed by $\varepsilon\downarrow0$
gives $I_R(t)\le C/t+C/R^2$.
Integrating \eqref{ep:local} from $r$ to $2r$ and using Fatou's
lemma as $R\to\infty$ now yields
\begin{equation}\label{ep:moments}
\begin{aligned}
 I(u_t)&\le C/t,\\
 \int_r^{2r}\left[L(u_t)+N(u_t)+
 \int u_t\bigl(|B|^2+\Pp(U,U)\bigr)\right]\dd t&\le C/r
 \qquad(r>0).
\end{aligned}
\end{equation}
Indeed, $(\tr B+Y)^2\le8|B|^2+2Y^2$.

For $W_t$ we can start at zero. Apply the local inequality
\eqref{ep:local} to $W_t+\varepsilon$ with $R$ fixed.
This inequality uses only the heat equation, positivity and (S).
Since $\rho$ belongs to the domain of every power of the Friedrichs
realization of $-\Delta$, strong continuity in the corresponding graph
norms and interior elliptic estimates give smooth convergence of
$P_t\rho$ to $\rho$ on compact sets. The initial term is bounded by
\[
 \int\zeta^4\frac{|\nabla\rho|^2}{\rho+\varepsilon}
 \le4\int|\nabla\eta|^2 .
\]
We set $|\nabla\rho|^2/\rho=0$ where $\rho=0$. On $[0,b]$ the
integrated cutoff error is at most
$CbR^{-4}(1+\varepsilon\operatorname{Vol} B_{2R}(o))$.
Integrate up to any $t\le b$ and use Fatou's lemma first as
$\varepsilon\downarrow0$ and then as $R\to\infty$. The resulting
bound for $I(W_t)$ and for the nonnegative time integrals is
independent of $b$. Using \eqref{ep:bochner} to bound $N$ as in
\eqref{ep:moments} and letting $b\to\infty$ gives
\begin{equation}\label{ep:rho}
 \sup_{t>0}I(W_t)+\int_0^\infty\left[
 L(W_t)+N(W_t)+\int W_t\bigl(|B|^2+\Pp(U,U)\bigr)\right]\dd t
 \le C_\rho .
\end{equation}

Since $\int|\nabla u_t|\le \sqrt{I(u_t)}$, the absolute value of
the derivative of $\int\zeta u_t$ is at most $C/(R\sqrt t)$.
Write $\lambda_0=\delta_x$ for the kernel and $\lambda_0=\rho\,\dmu$
for $W$. By convergence against compactly supported continuous
functions at time zero we obtain
\[
 \left|\int\zeta u_t-\int\zeta\,\dd\lambda_0\right|
 \le C\sqrt t/R .
\]
Taking $R\to\infty$ proves conservation of mass. Moreover,
$\zeta\sqrt{u_t}\to\sqrt{u_t}$ in $W^{1,2}$ since
$\int|\nabla\sqrt{u_t}|^2=I(u_t)/4<\infty$. Testing (S) with these
cutoffs and applying Fatou's lemma to the potential term gives
\begin{equation}\label{ep:mass}
 \int u_t=1,\qquad \int q u_t\le \tfrac14 I(u_t).
\end{equation}
For $p\in M$ let $a_D=\min\{d(p,\cdot),D\}$ and
$m_D(t)=\int a_D^2 u_t$, with $m_D(0)=\int a_D^2\,\dd\lambda_0$.
Test the heat equation with $\zeta a_D^2$ and integrate from zero.
For fixed $D$ the term involving $\nabla\zeta$ is at most
$CD^2\sqrt t/R$ in absolute value. The remaining term converges by
$|\nabla(a_D^2)|\le2D$ and $\int|\nabla u_t|\le C/\sqrt t$.
Thus $m_D$ is absolutely continuous on bounded time intervals, with
$|m_D'|\le2\sqrt{m_D I(u_t)}$ almost everywhere. Integrating the
inequality for $\sqrt{m_D+\varepsilon}$ and letting
$\varepsilon\downarrow0$ gives $\sqrt{m_D(t)}\le\sqrt{m_D(0)}+C\sqrt t$.
Take $p=x$ for the kernel and $p=o$ for $W$, then let $D\to\infty$ to get
\begin{equation}\label{ep:dist}
 \int H_t(x,y)d(x,y)^2\,\dd\mu_y\le Ct,\qquad
 \int W_t d(o,\cdot)^2\le C_\rho(1+t).
\end{equation}

On compact positive time intervals the spatial integral of
$u_t(Y^{3/2}+\sqrt Y|B|)$ is integrable in time by \eqref{ep:moments}.
Also, applying (S) to $\zeta\sqrt{u_t Y}$ bounds
$\int\zeta^2qu_tY$ by
$C\int u_t(|B|^2+Y^2)+CR^{-2}I(u_t)$.
By Fatou's lemma, $qu_tY$ is therefore integrable in space and time
on these intervals. Since
$|\Ric(U,U)|\le\Pp(U,U)+cqY$, the curvature term is absolutely
integrable with weight $u_t$. Integrate \eqref{ep:bochner} against
$\zeta$ from $a$ to $b$ for $0<a<b$. The term involving $\nabla\zeta$
tends to zero by the bound on $|\nabla(u_tY)|$, and the remaining
terms converge by dominated convergence. In particular $I(u_t)$ is
locally absolutely continuous on $(0,\infty)$ and
\begin{equation}\label{ep:diss}
 -\frac12\frac{\dd}{\dd t}I(u_t)
   =\int u_t\bigl(|B|^2+\Ric(U,U)\bigr)
 \quad\text{for almost every } t>0.
\end{equation}
By the same cutoff argument applied to $\diver(u_tU)$ we have
$\int u_t\tr B=-I(u_t)$ for almost every $t>0$.

\subsection{Entropy at small times}
Write $h(u)=-\int u\log u$ and $h_t(x)=h(H_t(x,\cdot))$. We prove
absolute integrability of $u_t\log u_t$ and the identities
\begin{equation}\label{ep:entropy}
\begin{aligned}
 h(u_b)-h(u_a)&=\int_a^b I(u_t)\,\dd t\quad (0<a<b),\\
 h(W_b)-h(\rho)&=\int_0^b I(W_t)\,\dd t .
\end{aligned}
\end{equation}
For $W$ use the convex regularization
$\Phi_\varepsilon(z)=(z+\varepsilon)\log(z+\varepsilon)
-\varepsilon\log\varepsilon$. Since $0\le W_t\le\|\rho\|_\infty$,
its derivative is bounded on the required range for fixed
$\varepsilon>0$. Integrate
$(\bp)\Phi_\varepsilon(W_t)=-|\nabla W_t|^2/(W_t+\varepsilon)$
against $\zeta$ on $[0,b]$. The cutoff error is bounded by
$C_{\varepsilon,\rho}R^{-1}\int_0^b\sqrt{I(W_t)}\,\dd t$ and
$|\Phi_\varepsilon(z)|\le C_{\varepsilon,\rho}z$ on this range.
The dissipation is at most $W_tY$, integrable by \eqref{ep:rho}.
Thus after $R\to\infty$,
\[
 \int\Phi_\varepsilon(W_b)=\int\Phi_\varepsilon(\rho)
   -\int_0^b\!\int \frac{|\nabla W_t|^2}{W_t+\varepsilon}\,\dd t.
\]
As $\varepsilon\downarrow0$, $\Phi_\varepsilon(z)$ decreases to
$z\log z$ since $\partial_\varepsilon\Phi_\varepsilon(z)=\log(1+z/\varepsilon)$.
For $\varepsilon\le1$ we have $\Phi_\varepsilon(z)\le C_\rho z$ on
this range. The right side has a finite limit by compact support of
$\rho$ and \eqref{ep:rho}. Monotone convergence applied to
$C_\rho W_b-\Phi_\varepsilon(W_b)$ proves absolute integrability
and \eqref{ep:entropy} for $W$.

For $u_t=H_t(x,\cdot)$ the large values cause no integrability issue
since $\int u_t^2=H_{2t}(x,x)<\infty$. We give details for small
values far from $x$ to avoid a global volume hypothesis. Choose $r>0$
so that $B_{2r}(x)$ lies in a normal chart with volume density at
most two. Let $0\le\xi\le1$ be smooth, zero on $B_r(x)$ and one
outside $B_{2r}(x)$. Choose a smooth $0\le\omega\le1$ equal to one
on $[0,1]$ and zero on $[2,\infty)$. Set
$\varphi_\varepsilon=-\omega\Phi_\varepsilon$. For $0<\varepsilon\le1$
we have $|\varphi_\varepsilon|\le C$ and
$|\varphi_\varepsilon''(z)|\le C/z$ for $z>0$, by direct differentiation
on $[0,1]$ and uniform smooth bounds on $[1,2]$.
For $0<\tau<t$ integrate
$(\partial_s-\Delta)\varphi_\varepsilon(u_s)=-\varphi_\varepsilon''(u_s)|\nabla u_s|^2$
against $\zeta_R\xi$ on $[\tau,t]$, with $s$ as time variable.
For fixed $\varepsilon$, $\varphi_\varepsilon'$ is bounded, so the
term with $\nabla\zeta_R$ is at most $C_\varepsilon\sqrt t/R$ in
absolute value. After $R\to\infty$, integration by parts on the
support of $\nabla\xi$ gives a term bounded by
$Ct\int|\Delta\xi|$. The initial term is bounded in absolute value by
$C_\varepsilon\int\xi u_\tau\le C_\varepsilon\tau/r^2$ by
\eqref{ep:dist}. Letting $\tau\downarrow0$ gives
\begin{align*}
 \int \xi\varphi_\varepsilon(u_t)
 &\le C_\xi t+C\int_0^t\!\int_{M\setminus B_r(x)} u_s Y\,\dd s\\
 &\le C_\xi t+\frac{C}{r}\int_0^t\sqrt{sL(u_s)}\,\dd s
 \le C_\xi t+\frac{C}{r}\sqrt t .
\end{align*}
For the second line, $\int_{M\setminus B_r(x)}u_s\le Cs/r^2$ by
\eqref{ep:dist}, so Cauchy--Schwarz bounds the inner integral by
$C\sqrt{sL(u_s)}/r$. Also \eqref{ep:moments} gives
$\int_a^{2a}\sqrt{sL(u_s)}\,\dd s\le C\sqrt a$,
which we sum for $a=t/2,t/4,\dots$.
Since $\varphi_\varepsilon(z)\ge-Cz$ and increases as
$\varepsilon\downarrow0$, apply monotone convergence after adding
$Cu_t$ to the integrand. On $\{u_t\le1\}$ the limit of
$\varphi_\varepsilon(u_t)$ is $-u_t\log u_t$. The contribution from
$\{u_t>1\}$ is absolutely integrable by the $L^2$ bound, and restoring
the discarded part there only decreases the entropy. This proves
the same upper bound for $-\int\xi u_t\log u_t$. The complementary
weight has compact support, proving absolute integrability on $M$.

For the complementary weight put $m_t=\int (1-\xi)u_t$.
By \eqref{ep:dist}, $1-m_t=O_x(t)$. In normal coordinates at $x$,
\[
 Z_t:=\int (1-\xi)e^{-d(x,\cdot)^2/t}\,\dmu
 \le 2\int_{\R^4}e^{-|v|^2/t}\,\dd v=2\pi^2t^2 .
\]
Compare the probability densities $u_t/m_t$ and
$Z_t^{-1}e^{-d(x,\cdot)^2/t}$ relative to $(1-\xi)\,\dd\mu$.
Nonnegativity of relative entropy gives
\[
 -\int (1-\xi)u_t\log u_t
 \le t^{-1}\int (1-\xi)u_t d(x,\cdot)^2
       +m_t\log(Ct^2/m_t).
\]
The first term is bounded by \eqref{ep:dist}. For each fixed $x$,
$(1-m_t)\log t\to0$ and the exterior upper bound tends to zero.
Adding the two estimates yields the pointwise statement
\begin{equation}\label{ep:initial}
 \limsup_{t\downarrow0}\bigl(h_t(x)-2\log t\bigr)\le C
 \quad\text{with }C\text{ independent of }x .
\end{equation}
To obtain \eqref{ep:entropy} for the kernel on $[a,b]$, replace
$\Phi_\varepsilon$ above a level $j>1$ by its tangent line at $j$.
The chain rule for this $C^{1,1}$ function gives the dissipation
$\mathbf 1_{\{u_t<j\}}|\nabla u_t|^2/(u_t+\varepsilon)$.
Remove the spatial cutoff as for $W$, send $j\to\infty$ and then
$\varepsilon\downarrow0$. The dissipations increase to $u_tY$ and
the endpoint terms converge by dominated convergence. Indeed the
tangent truncations lie between $(1+\log\varepsilon)z$ and
$\Phi_\varepsilon(z)$, and for $0<\varepsilon\le1$ we have
$z\log z\le\Phi_\varepsilon(z)\le\Phi_1(z)\le z+z^2$.

\subsection{A sharp averaged entropy bound}
The coefficient of $\log r$ in the next estimate is needed in the
subsequent integration in the initial variable.
\begin{proposition}\label{prop:ep-average}
For $s\ge r>0$ one has
\begin{equation}\label{ep:average}
\begin{aligned}
 h_r(x)&\le 2\log r+C+C\sqrt r\int_0^r t^{-1/2}P_tq(x)\,\dd t,\\
 \int W_s h_r&\le 2\log r+C .
\end{aligned}
\end{equation}
The first inequality holds for every $x\in M$ and allows the value
$+\infty$ on the right. The second is an upper bound in the extended
real sense. At this stage we assert $\int W_s\max\{h_r,0\}<\infty$
and allow $\int W_s h_r=-\infty$.
\end{proposition}

\begin{proof}
Fix $x$ and let $u_t=H_t(x,\cdot)$, $I(t)=I(u_t)$.
For $K\ge1$ and a small fixed $\alpha>0$ define
$\theta=\min\{(tY/K)^\alpha,1\}$. Apply \eqref{ep:coercive}
with $m=\zeta^4\theta$, first replacing $Y$ by $Y+\varepsilon$
in the weight alone. Since
$\sqrt Y|\nabla\log\theta|\le2\alpha|B|$ for the regularized
weight, the corresponding error is absorbed for small $\alpha$.
As in \eqref{ep:local}, after absorption the cutoff error is at most
$C\int u_t|\nabla\zeta|^4\le CR^{-4}$. Work at times when
\eqref{ep:diss}, the trace identity and the integrability of
$u_t(|B|^2+Y^2+qY)$ hold. These conditions are independent of $K$
and hold almost everywhere. Send $\varepsilon\downarrow0$ and then
$R\to\infty$ by dominated convergence. In \eqref{ep:diss} discard
$\Pp(U,U)\ge0$ and use $(1-\theta)Y\le K/t$ for the remaining
potential term. For some $0<d<1$ this gives
\[
 -\tfrac12 I'(t)\ge
 \int u_t\bigl[(1-\theta)|B|^2+d\theta(|B|^2+Y^2)\bigr]
       -\frac{cK}{t}P_tq(x).
\]
Set $D_0=1-(1-d)\theta$. In dimension four,
$t^2D_0|B|^2+t\tr B\ge-1/D_0$ and $1/D_0-1\le C_d\theta$.
For $tY$ above a fixed threshold the term $d\theta(tY)^2$
dominates $C_d\theta$, while below it $\theta\le C_dK^{-\alpha}$.
Using $\int u_t\tr B=-I(t)$, we conclude
\[
 \frac{\dd}{\dd t}(t^2 I(t)-2t)
 \le CK^{-\alpha}+CtK P_tq(x).
\]
Choose $K=(r/t)^{1/2}$ at each $0<t\le r$ and put
\[
 A_r(t)=t^2I(t)-2t,\qquad
 F_r(t)=C(t/r)^{\alpha/2}+C\sqrt{rt}\,P_tq(x).
\]
By \eqref{ep:moments} and \eqref{ep:mass}, $A_r(t)\to0$ as
$t\downarrow0$ and $P_tq(x)\le C/t$, so $F_r\in L^1(0,r)$.
Integrating $A_r'\le F_r$ first away from zero and then passing to
the limit gives $A_r(t)\le\int_0^t F_r(v)\,\dd v$. For $0<\tau<r$,
\eqref{ep:entropy} and Tonelli's theorem for the nonnegative upper
bound give
\[
\begin{aligned}
 h_r(x)-2\log r-h_\tau(x)+2\log\tau
 &=\int_\tau^r A_r(t)t^{-2}\,\dd t\\
 &\le\int_0^r F_r(v)\left(\frac{1}{\max\{v,\tau\}}-\frac1r\right)\dd v\\
 &\le\int_0^r F_r(v)\,\frac{\dd v}{v}.
\end{aligned}
\]
Now apply \eqref{ep:initial} as $\tau\downarrow0$ and use
$\int_0^r(t/r)^{\alpha/2}\dd t/t=2/\alpha$. This proves the first bound.
For the second use symmetry, Tonelli and \eqref{ep:mass} to obtain
\[
 \int W_s P_tq=\int W_{s+t}q\le C/(s+t).
\]
Thus the nonnegative error has $W_s$-integral bounded by
\[
 \frac{C\sqrt r}{s}\int_0^r t^{-1/2}\,\dd t\le Cr/s.
\]
It follows that the positive part of $h_r$ is integrable against
$W_s$ and that the second inequality holds since $r\le s$.
\end{proof}

\section{Heat estimates in the initial variable}\label{sec:source}

We keep the conventions of Section~\ref{sec:endpoint}. In particular
the distribution with initial density $\rho$ has density $W_s$ after
time $s$. Write $\langle f\rangle_s=\int W_s f$, with $W_0=\rho$.
The next construction avoids a priori assumptions on second moments
of logarithmic derivatives in the initial variable.

\subsection{Finite partitions of the terminal space}
Choose an increasing sequence of finite Borel partitions $\pi$ generating
the Borel $\sigma$-algebra modulo null sets. Such a sequence is obtained
from a countable basis. Discard cells of zero volume. For a cell $D_i$
put $u_i(x,t)=P_t\mathbf1_{D_i}(x)$. These functions are smooth and
positive for $t>0$, and $\sum_i u_i=1$ by \eqref{ep:mass}.
Use the notation $U_i,Y_i,B_i$ of Section~\ref{sec:endpoint} for $u_i$,
and set $\tau_i=\partial_t\log u_i$. Denote summation with weights $u_i$
by $\E$. We use the tensors and scalars
\[
 \Mcov=\E(U_i\otimes U_i),\qquad F=\tr\Mcov,\qquad
 J=\E|B_i|^2,\qquad R_4=\E Y_i^2,\qquad G=2t\Mcov .
\]
We identify vectors with covectors via $g$ and use a colon for the
metric contraction of two tensors. Tensor norms are induced by $g$.
We write $F_t^\pi(x)=F(x,t)$ for the time slice associated with $\pi$,
and similarly for the other quantities. We usually suppress $\pi$.
Twice differentiating $\sum_i u_i=1$ gives
$\E U_i=0$ and $\E B_i=-\Mcov$. Hence $J\ge|\Mcov|^2$ and $R_4\ge F^2$.
By \eqref{ep:bochner} and Cauchy--Schwarz,
\begin{equation}\label{src:bounds}
\begin{aligned}
 (\bp)F&=-2(J+\Ric:\Mcov),\\
 \max\{|\nabla F|,|\nabla\Mcov|\}
    &\le \sqrt F\big(2\sqrt J+\sqrt{R_4}\big).
\end{aligned}
\end{equation}

For $t>0$ set
$\F_t(x)=\int H_t(x,y)|\nabla_x\log H_t(x,y)|^2\,\dmu_y$.
Allowing infinite second moments, we have
\begin{equation}\label{src:limit}
 F_t^\pi(x)\uparrow\F_t(x),\qquad
 \F_{t+r}(x)\le\F_t(x)\quad(r>0),\qquad
 \E\tau_i^2\le N(H_t(x,\cdot)).
\end{equation}
To justify the differentiations, on a small space-time neighborhood of
$(x,t)$ the kernel and its derivatives of any fixed order in the source
variables are bounded by $C_{x,t}H_{2t}(x,y)$, uniformly in $y$.
Indeed interior derivative estimates bound the derivatives by a local
supremum on a slightly larger cylinder, and the local parabolic Harnack
inequality bounds that supremum by the later value at $x$. The cylinders
are relatively compact and stay at positive time. The majorant is
integrable in $y$.

Thus $U_i$ is the conditional mean of $\nabla_x\log H_t(x,y)$ in
$D_i$ for the probability $H_t(x,y)\,\dmu_y$, and similarly for $\tau_i$.
Conditional Jensen gives the last bound. The conditional means converge
almost surely along the partitions by martingale convergence in $L^1$.
Their second moments increase to the full moment by Jensen and Fatou,
including when it is infinite. If one evolves the terminal point for a
further time $r$, the conditional mean of the old logarithmic gradient
given the new point equals the new logarithmic gradient. This follows by
differentiating the semigroup identity, first integrated against bounded
functions. Another application of Jensen gives the middle inequality.

\subsection{An integrated bound uniform in the partition}
Let $p$ be a smooth positive weight and $\zeta$ the cutoff used in
Section~\ref{sec:endpoint}. For $\theta=1$ or
$\theta=\min\{(tF/K)^\alpha,1\}$ with $K\ge1$ and sufficiently small
fixed $\alpha>0$, set $m=\zeta^4p\theta$. Then
\begin{equation}\label{src:coercive}
 \int m(J-cqF)\ge d\int m(J+R_4)
 -C\int p\big(\zeta^4|\nabla\log p|^4+|\nabla\zeta|^4\big).
\end{equation}
In fact, when $\theta$ depends on $F$, replace $F$ in its definition
by $F+\varepsilon$ so that $\sqrt m$ is Lipschitz. Apply
\eqref{ep:coercive} to the $u_i$ and sum. With $D=\nabla\log m$
on $\{m>0\}$ and $D=0$ elsewhere, Cauchy--Schwarz bounds the summed error by
\[
 C\int m\left[\sqrt F|D|\big(\sqrt J+\sqrt{R_4}\big)+F|D|^2\right].
\]
By \eqref{src:bounds}, $\sqrt F|\nabla\log\theta|\le
\alpha(2\sqrt J+\sqrt{R_4})$. This part of the error is absorbed by
choosing $\alpha$ small. For the other two parts of $D$ use
$F^2\le R_4$ and Young's inequality, then send $\varepsilon$ to zero.
In particular the constants do not depend on the number of cells.

Fix a total time $B_0>0$, let $s=B_0-t$ and write $L_s=L(W_s)$ for $s>0$.
For $0<t<B_0$ put $Z_R(t)=\int\zeta^4W_s F_t$. Differentiating gives
\[
 Z_R'=-2\int\zeta^4 W_s(J+\Ric:\Mcov)
       +4\int\zeta^3\ip{\nabla\zeta}{F\nabla W_s-W_s\nabla F}.
\]
The last integral in absolute value is bounded, for every $\epsilon>0$,
by $\epsilon\int\zeta^4 W_s(J+R_4)+C_\epsilon(L_s+R^{-4})$
by \eqref{src:bounds} and Young's inequality. Using \eqref{src:coercive}
with $p=W_s$ and $\theta=1$ gives
\begin{equation}\label{src:diff}
 Z_R'\le -d\int\zeta^4W_s(J+R_4+\Pp:\Mcov)+C(L_s+R^{-4}).
\end{equation}
Since $\int\zeta^4W_s R_4\ge Z_R^2$, this implies
\begin{equation}\label{src:riccati}
 Z_R(t)\le C/t+C\int_{t/2}^t L_{B_0-u}\,\dd u+CtR^{-4}.
\end{equation}
Indeed subtract the accumulated nonnegative error starting at $t/2$.
While the difference is positive its derivative is bounded above by
$-d$ times its square, and it cannot cross zero upwards.

Fix $0<\varepsilon<B_0$. For fixed $R$, local smooth convergence
$W_s\to\rho$ gives $Z_R(B_0)=\int\zeta^4\rho F_{B_0}$ by continuity.
Since $L_s$ is integrable near zero by \eqref{ep:rho},
\eqref{src:riccati} extends to $t=B_0$ and bounds $Z_R$ uniformly
for $R\ge1$ on $[\varepsilon,B_0]$. We never need a value for $L_0$.
Integrate \eqref{src:diff} over $[\varepsilon,B_0-\eta]$ and
discard the nonnegative terminal value of $Z_R$. Let $\eta\downarrow0$
by monotone convergence on the nonnegative terms, then use Fatou's
lemma as $R\to\infty$. This gives space-time integrability of
$W_s(J+R_4+\Pp:\Mcov)$. Taking $\theta=1$ and $p=W_s$ in
\eqref{src:coercive} bounds $c\int\zeta^4W_s qF$ by
$\int\zeta^4W_sJ+C(L_s+R^{-4})$. Thus $W_sqF$ is also integrable.
The cutoff terms vanish after time integration since
\[
 \int_\varepsilon^{B_0}\!\!\int
 \big(F|\nabla W_s|+W_s|\nabla F|\big)\,\dd t<\infty
\]
by \eqref{src:bounds}, \eqref{ep:rho} and Cauchy--Schwarz.
For example the spatial integral of $F|\nabla W_s|$ is at most
$\langle R_4\rangle_s^{1/2}I(W_s)^{1/2}$.
At each time $Z(t)=\langle F_t\rangle_s$ is finite by
\eqref{src:riccati} and Fatou's lemma, so $Z_R(t)\to Z(t)$ by
dominated convergence. Passing to the limit in the integrated
identity for $Z_R'$ on every subinterval, including those ending at
$B_0$, proves that $Z$ is locally absolutely continuous on
$(0,B_0]$ and $Z'=-2\langle J+\Ric:\Mcov\rangle_s$ almost everywhere.

Introduce
\[
 \mathcal Q=4-4tF+4t^2(J+\Ric:\Mcov),\qquad
 Y_{\mathcal Q}=\langle\mathcal Q\rangle_s,\qquad z(t)=2t-t^2Z(t).
\]
The identity for $z'$ and the last inequality below hold for almost
every $0<t<B_0$. The bound for $Z$ holds whenever $s\ge t>0$.
\begin{equation}\label{src:control}
\begin{aligned}
 z'&=Y_{\mathcal Q}/2,\qquad Z(t)\le C/t\quad\text{if }s\ge t,\\
 t^2\langle J+R_4+\Pp:\Mcov\rangle_s
 &\le C\big(Y_{\mathcal Q}+C+Ct^2L_s\big).
\end{aligned}
\end{equation}
The identity follows by differentiating $z$.
For the bound on $Z$ use $\int_s^{s+t/2}L_u\,\dd u\le C/s$
from \eqref{ep:moments}. For the last inequality remove the cutoff
in \eqref{src:coercive} at almost every time and absorb $4tF$ using
$F^2\le R_4$.

\subsection{Mutual information}
Let $X_u$ denote the Markov process with initial density $\rho$
and transitions $H_u$, with generator $\Delta$. Only its joint
laws at finitely many times are used. Write $\mi(A;B)$ for the
relative entropy of the joint law with respect to the product of
its marginals. For a density ratio $r$ relative to a probability
measure $\lambda$ this entropy is $\int r\log r\,\dd\lambda$,
with $0\log0=0$. For $0\le s<B_0$ we claim
\begin{equation}\label{src:mi}
\begin{aligned}
 \mi(X_s;X_{B_0})
   &=\mi(X_0;X_{B_0})+
       \int_0^s\langle\F_{B_0-u}\rangle_u\,\dd u\\
   &=h(W_{B_0})-\langle h_{B_0-s}\rangle_s .
\end{aligned}
\end{equation}
All quantities are finite. For a related expression in terms of
conditional entropy see Lessa \cite[Lemma~2.10]{Lessa}.

For a finite partition let $\gamma_i=\int_{D_i}W_{B_0}>0$ and
$D_t^\pi=\sum_i u_i\log(u_i/\gamma_i)$. Then
\[
 (\bp)D_t^\pi=-F_t^\pi,\qquad
 |D_t^\pi|\le C_\pi,\qquad |\nabla D_t^\pi|\le C_\pi\sqrt{F_t^\pi}.
\]
The last inequality follows by Cauchy--Schwarz and boundedness of
$z(\log z)^2$ on $(0,1]$. Differentiating
$\langle D_t^\pi\rangle_{B_0-t}$ as above gives derivative
$-\langle F_t^\pi\rangle_{B_0-t}$. The boundary integrals vanish
by \eqref{ep:rho}, \eqref{src:riccati} and the displayed bounds.
Here $C_\pi$ may also depend on $B_0$ and $\rho$.
As $s\downarrow0$, local convergence and equality of the masses
give $\|W_s-\rho\|_1\to0$. Also $D_{B_0-s}^\pi\to D_{B_0}^\pi$
uniformly on the compact support of $\rho$. Hence the integrated
identity extends to $s=0$.
Since $\langle D_{B_0-s}^\pi\rangle_s$ is the mutual information
of $X_s$ and the cell containing $X_{B_0}$, this proves the
first equality with the terminal point quantized.

On refinement the relative entropies increase to their full values.
Indeed the density ratio of the joint law relative to
$W_s(x)W_{B_0}(y)\,\dmu_x\,\dmu_y$ is
$H_{B_0-s}(x,y)/W_{B_0}(y)$. Given $x$ and the cell $D_i$
containing $y$, its conditional expectation under this product law is
$u_i(x,B_0-s)/\gamma_i$. The claim follows by conditional Jensen,
martingale convergence and Fatou applied to $z\log z+1/e$.
On the right use
\eqref{src:limit} and monotone convergence. The time integral is
finite by \eqref{src:riccati} and \eqref{ep:rho}. At $s=0$ the
initial information is finite since
$\int H_{B_0}(x,y)^2\,\dmu_y=H_{2B_0}(x,x)$ is bounded on the support
of $\rho$ and $\int W_{B_0}|\log W_{B_0}|<\infty$. Indeed these
control the positive part of the log density ratio under the joint
law, and the negative part has integral at most $1/e$.
This also gives $\mi(X_0;X_{B_0})\le\mi(X_0;X_1)<\infty$ for $B_0\ge1$
by data processing. Finally, finiteness of the relative entropy and
integrability of $\log W_{B_0}$ under the terminal law imply absolute
integrability of $\log H_{B_0-s}(X_s,X_{B_0})$ under the joint law.
Expanding the log density ratio proves the last equality in
\eqref{src:mi}.

\subsection{Time integrability of the squared heat density}
From now on we argue by contradiction and assume that $q$ is positive
somewhere. Choose $\rho$ to be the square of a smooth function supported
in a ball on which $q\ge q_0>0$, normalized by $\int\rho=1$.
As before, put $W_s=P_s\rho$.

For $D>0$ put $g_D=\int_0^D W_s\,\dd s$. By the $L^2$ semigroup identity,
$g_D$ belongs to the domain of the Laplacian and
$-\Delta g_D=\rho-W_D$. We may use (S) on $W^{1,2}(M)$ by density and
Fatou's lemma. In particular,
\[
 \left(\int \rho g_D\right)^2
 \le \left(\int_{\{q>0\}}\frac{\rho^2}{q}\right)\int qg_D^2
 \le C\int |\nabla g_D|^2
 \le C\int \rho g_D .
\]
The last inequality uses
$\int|\nabla g_D|^2=\int g_D(\rho-W_D)\le\int\rho g_D$.
Thus $\int\rho g_D$ is bounded independently of $D$.
By symmetry and the semigroup identity,
\[
 \int\rho g_D=\int_0^D\|W_{s/2}\|_2^2\,\dd s
             =2\int_0^{D/2}\|W_v\|_2^2\,\dd v .
\]
Letting $D\to\infty$ gives
\begin{equation}\label{cl:return}
  \int_0^\infty\|W_s\|_2^2\,\dd s<\infty .
\end{equation}

\section{Averaged entropy and the scalar curvature bound}\label{sec:average}

\subsection{Exterior products of the initial gradients}
We now use (R). The objective is a lower bound of $2$ for
$Y_{\mathcal Q}$ up to an error integrable in logarithmic time.
For a finite partition, set $D_G=|g-G|^2$ and denote the eigenvalues
of $g^{-1}G$ by $0\le\lambda_1\le\cdots\le\lambda_4$.
By $\adj G$ we mean the symmetric two-tensor obtained by lowering
the raised index of the classical adjugate of $g^{-1}G$. This
definition includes singular $G$. The operators $\star$ and $\dd^*$
denote the Hodge star and the formal $L^2$ adjoint of the exterior
derivative $\dd$, respectively.
Choose a smooth cutoff $0\le\chi\le1$ of $\tr G$, equal to one up to
$4+\sqrt8$ and zero beyond $5+\sqrt8$. Define the one-forms
\[
 \alpha_i=\sqrt{2tu_i}\,\dd\log u_i,\qquad
 \omega_I=\chi\,\star(\alpha_{i_1}\wedge\alpha_{i_2}\wedge\alpha_{i_3}),
 \qquad B_G=\sum_I|\omega_I|^2 ,
\]
where $I=(i_1,i_2,i_3)$ runs over strictly increasing triples of cell
indices. If $M$ is nonorientable, use $\star$ on the orientation
double cover. The deck involution changes the sign of each $\omega_I$.
The norms and tensor squares used below therefore descend, and
integrals of lifted quantities are divided by two.

Since $G=\sum_i\alpha_i\otimes\alpha_i$, the Cauchy--Binet identity
on third exterior powers gives
\begin{equation}\label{av:algebra}
 \sum_I\omega_I\otimes\omega_I=\chi^2\adj G,\qquad
 B_G=\chi^2\sigma_3(G)\le C,\qquad
 D_G\ge2-4B_G^{1/3},
\end{equation}
where $\sigma_j(G)$ is the elementary symmetric polynomial of degree
$j$ in the eigenvalues. In an orthonormal eigenbasis, the diagonal
entries of $\adj G$ are $\prod_{k\ne j}\lambda_k$, whose sum is
$\sigma_3(G)$. The cutoff bounds this sum wherever $\chi\ne0$.
To see the last inequality, it suffices to consider $D_G<2$.
In this case $|\tr G-4|\le2\sqrt{D_G}$ and $\chi=1$.
Now $\lambda_2^3\le\lambda_2\lambda_3\lambda_4\le B_G$ and
$(1-\lambda_1)^2+(1-\lambda_2)^2\ge2-4\lambda_2$.

\begin{lemma}\label{lem:av-scalar}
For almost every $0<t<B_0$ and $s=B_0-t$ we have
\begin{equation}\label{av:scalar}
 \kappa\langle B_G\rangle_s
 \le C\left[I(W_s)+t\langle J+R_4+\Pp:\Mcov\rangle_s\right]
       +Cb\langle\mathbf1_E\rangle_s .
\end{equation}
Here $C$ can depend on $a$ but is independent of the partition.
\end{lemma}

\begin{proof}
Since $\nabla\alpha_i=\sqrt{2tu_i}\,(B_i+\tfrac12 U_i\otimes U_i)$,
we have $\sum_i|\nabla\alpha_i|^2\le Ct(J+R_4)$.
Where $\chi$ or its derivative is nonzero, $\sum_i|\alpha_i|^2=\tr G$
is bounded. Differentiating a triple product and summing the squares
costs at most $C(\sum_i|\alpha_i|^2)^2\sum_i|\nabla\alpha_i|^2$.
The differentiated cutoff is controlled using
$|\nabla\tr G|^2\le4\tr G\sum_i|\nabla\alpha_i|^2$. Thus
\[
 \sum_I|\nabla\omega_I|^2\le Ct(J+R_4).
\]
In an eigenbasis of $G$, equation \eqref{av:algebra} yields
\[
 \Scal B_G-\sum_I\Ric(\omega_I,\omega_I)
  =\chi^2\sum_j\Ric_{jj}\lambda_j
                   \sigma_2(\lambda_1,\ldots,\widehat\lambda_j,\ldots,\lambda_4)
  \le C\Pp:G .
\]
The hat omits the indicated eigenvalue. In this upper bound we use
$\Ric_{jj}\le\Pp_{jj}$ and $\Pp\ge0$.

For any smooth compactly supported one-form $\xi$, integration of the
Weitzenb\"ock formula gives
\[
 \int\Ric(\xi,\xi)=\int\big(|\dd\xi|^2+|\dd^*\xi|^2-|\nabla\xi|^2\big)
                   \le C\int|\nabla\xi|^2.
\]
Use this with $\xi=f\omega_I$ and (R) with $\phi=f|\omega_I|$,
where $f=\zeta\sqrt{W_s}$. In the nonorientable case we apply the
one-form identity on the cover and (R) on $M$, since $f|\omega_I|$
descends. These tests follow by $W^{1,2}$ approximation on a fixed
compact neighborhood. Sum over $I$ and use $|\nabla|\xi||\le|\nabla\xi|$
to obtain
\[
 \kappa\int f^2 B_G
 \le C\int|\nabla f|^2
   +C\int f^2\big[t(J+R_4)+\Pp:G+b\mathbf1_E\big].
\]
Since $\int|\nabla f|^2\le C(I(W_s)+R^{-2})$, letting $R\to\infty$
proves \eqref{av:scalar}. This passage uses no prior integrability
of the scalar curvature.
\end{proof}

\subsection{The loss of two dimensions in the averaged entropy}
By \eqref{cl:return} and monotonicity of $\|W_s\|_2$,
$s\|W_s\|_2^2\le\int_0^s\|W_v\|_2^2\,\dd v\le C_\rho$ for $s>0$.
Thus
\begin{equation}\label{av:exception}
 \langle\mathbf1_E\rangle_s\le \mu(E)^{1/2}\|W_s\|_2
                 \le C_\rho\mu(E)^{1/2}s^{-1/2}.
\end{equation}
In the rest of the proof constants may depend on the data in (S) and
(R), on $\mu(E)$ and on $\rho$. They are uniform in $T$ and $\pi$.

\begin{proposition}\label{prop:average}
Under (S) and (R), with $\rho$ chosen as at the end of
Section~\ref{sec:source} so that \eqref{cl:return} holds, one has
for every $T\ge1$
\begin{equation}\label{src:avg}
 \langle h_T\rangle_T\le\log T+C .
\end{equation}
\end{proposition}

\begin{proof}
Set $B_0=2T$, $1\le t\le T$ and $s=2T-t$.
Write $r_+=\max\{r,0\}$ for the positive part of a real number.
We claim that, uniformly over the partitions,
\begin{equation}\label{av:target}
 \int_1^T(2-Y_{\mathcal Q})_+\,\frac{\dd t}{t}\le C .
\end{equation}
Take $t$ such that $L_s$ and
$\langle J+R_4+\Pp:\Mcov+qF\rangle_s$ are finite. By
\eqref{ep:rho} and Section~\ref{sec:source}, this excludes only
a null set, independent of $K$. For any $K\ge1$, take
$\theta=\min\{(tF/K)^\alpha,1\}$ as in \eqref{src:coercive} and
apply that estimate to the part of $J-cqF$ with weight $\theta W_s$.
The stated integrability allows removal of the cutoff by dominated
convergence. For the remaining part use
$(1-\theta)F\le K/t$ and $\langle q\rangle_s\le C/s$.
We get
\begin{align*}
 Y_{\mathcal Q}
 &\ge\left\langle 4-4tF+4t^2\big[(1-\theta)J+
          d\theta(J+R_4)+\Pp:\Mcov\big]\right\rangle_s\\
 &\hspace{20mm}{}-CtK/s-Ct^2L_s .
\end{align*}
Take $0<d<1$. For $tF$ larger than a fixed constant the integrand
in brackets with the terms $4-4tF$ included is at least $2$, since
$J\ge|\Mcov|^2\ge F^2/4$. When $tF$ is bounded we have
$\theta\le CK^{-\alpha}$ and
\[
 4-4tF+4t^2[1-(1-d)\theta]J
 \ge 4-4tF+4t^2|\Mcov|^2-CK^{-\alpha}=D_G-CK^{-\alpha}.
\]
Here we first use $J\ge|\Mcov|^2$ with a nonnegative coefficient and
then $|\Mcov|\le F$, since $\Mcov$ is positive semidefinite.
Thus \eqref{av:algebra} and Jensen give
\begin{equation}\label{av:lower}
 Y_{\mathcal Q}\ge 2-C\langle B_G\rangle_s^{1/3}
                -CK^{-\alpha}-CtK/s-Ct^2L_s .
\end{equation}

On the set where $Y_{\mathcal Q}<2$, estimates \eqref{src:control},
\eqref{av:scalar}, \eqref{ep:moments} and \eqref{av:exception} imply
\[
 \langle B_G\rangle_s\le C\left[T^{-1/2}+t^{-1}(1+t^2L_s)\right].
\]
Choose $K=(T/t)^{1/2}$ at time $t$. For $x\ge0$, $t\ge1$ we have
$t^{-1/3}(1+x)^{1/3}\le t^{-1/3}+x$. It follows from
\eqref{av:lower} that almost everywhere on $[1,T]$
\[
 (2-Y_{\mathcal Q})_+
 \le C\left[T^{-1/6}+t^{-1/3}
           +(t/T)^{\alpha/2}+(t/T)^{1/2}+t^2L_{2T-t}\right].
\]
The first four terms have uniformly bounded integrals against
$\dd t/t$ since $T^{-1/6}\log T$ is bounded,
$\int_1^\infty t^{-4/3}\,\dd t=3$ and
$\int_1^T(t/T)^\beta\,\dd t/t\le1/\beta$ for $\beta>0$.
For the last term use \eqref{ep:moments} to get
\[
 \int_1^T t L_{2T-t}\,\dd t\le T\int_T^{2T}L_s\,\dd s\le C .
\]
This proves \eqref{av:target}.

Finally put $\mathcal U(t)=\langle D_t^\pi\rangle_{2T-t}+2\log t$.
By the finite-partition identity in Section~\ref{sec:source} and
\eqref{src:control}, we have
$\mathcal U'=z/t^2$ and $z'=Y_{\mathcal Q}/2$ almost everywhere,
with $z(1)\ge-C$. Both functions are absolutely continuous.
Integrating twice and using Fubini's theorem gives
\begin{align*}
 \mathcal U(T)-\mathcal U(1)
 &=z(1)(1-1/T)
     +\tfrac12\int_1^T(1/t-1/T)Y_{\mathcal Q}\,\dd t\\
 &\ge\log T-C .
\end{align*}
Indeed, replacing $Y_{\mathcal Q}$ by $2$ gives
$\log T-1+1/T$ in the integral term, and the loss is at most
$\tfrac12\int_1^T(2-Y_{\mathcal Q})_+\,\dd t/t$ by positivity of the
kernel. This is bounded by \eqref{av:target}.
For fixed $T$, refine the partition. By \eqref{src:mi} the difference
on the left tends to
$\langle h_1\rangle_{2T-1}-\langle h_T\rangle_T+2\log T$,
as the two copies of $h(W_{2T})$ cancel. The term
$\langle h_1\rangle_{2T-1}$ is bounded above by \eqref{ep:average}.
This proves \eqref{src:avg}.
\end{proof}

\section{Two time integrals of the heat flow}\label{sec:potentials}

We will use the averaged estimate \eqref{src:avg} to show that
$h(W_T)\le\log T+C$ for all $T\ge1$. To control the mutual information
in \eqref{src:mi}, we construct two successive time integrals of $W_s$.
We keep the density $\rho$ chosen in Section~\ref{sec:source} and
the convention on constants in Section~\ref{sec:average}. In particular,
the constants are independent of $T\ge1$ and the finite partition.

\subsection{The first time integral}
Let $\chi(s)=1$ on $[0,T]$ and $\chi(s)=2-s/T$ on $[T,2T]$. Define
\[
 w=\int_0^{2T}\chi(s)W_s\,\dd s,\qquad
 m=\frac1T\int_T^{2T}W_s\,\dd s,\qquad
 \mathcal E=\int w|\nabla\log w|^2 .
\]
Both $w$ and $m$ are positive, with $\int w=3T/2$ and $\int m=1$.
Since $\rho\in C_c^\infty(M)$, $s\mapsto W_s$ is continuous in
the graph norm of every power of the $L^2$ Laplacian up to $s=0$.
Thus the time integrals here belong to the domains of all these
powers, hence to $W^{1,2}(M)$, and are smooth by interior elliptic
regularity. Integration by parts in time gives
$-\Delta w=\rho-m$ in $L^2$.

\begin{lemma}\label{lem:cl-energy}
The first time integral satisfies
\begin{equation}\label{cl:energy}
 \mathcal E\le h(W_T)-\log T+C .
\end{equation}
\end{lemma}

\begin{proof}
We first compare the entropy of $m$ with that of $W_T$.
For $G_T(x)=\sup_{T\le s\le 2T}W_s(x)$, \eqref{ep:moments} gives
\[
 \int G_T\le 1+\int_T^{2T}\!\int|\partial_s W_s|\,\dd s
 \le 1+\left(T\int_T^{2T}N(W_s)\,\dd s\right)^{1/2}\le C .
\]
The positive part of $W_s\log(W_s/m)$ is bounded by
$W_s\log(G_T/m)$ and the negative part by $m/e$. The time average of
the first majorant has integral $\int m\log(G_T/m)\le\log\int G_T$
by Tonelli and Jensen. Moreover $W_s\le\|\rho\|_\infty$, and
\eqref{ep:entropy} and \eqref{ep:moments} give
$h(W_s)\le h(W_T)+C$ for $T\le s\le2T$. Thus for fixed $T$,
$\int W_s|\log W_s|$ is bounded on this interval. The inequality
\[
 m|\log m|\le \frac1T\int_T^{2T}
 \big(W_s|\log W_s|+W_s|\log(W_s/m)|\big)\,\dd s
\]
now gives absolute integrability and justifies the use of Fubini in
\begin{align*}
 h(m)-\frac1T\int_T^{2T}h(W_s)\,\dd s
 &=\frac1T\int_T^{2T}\!\int W_s\log(W_s/m)\,\dd s\\
 &\le\int m\log(G_T/m)\le\log\int G_T .
\end{align*}
In particular $h(m)\le h(W_T)+C$.

At each point the measure $W_s\,\dd s/(Tm)$ on $[T,2T]$ has mass one,
and the mean of $\chi$ for this measure is at most $w/(Tm)$.
Jensen's inequality for $-\log$ gives
\[
 \int m\log(Tm/w)\le \frac1T\int_T^{2T}-\log\chi(s)\,\dd s=1 .
\]
The negative part on the left is at most $w/T$. Consequently
$m\log w$ is integrable. Test $-\Delta w=\rho-m$ with
$\log(1+w/\varepsilon)$, which belongs to $W^{1,2}(M)$ by Lipschitz
composition. The two densities have the same mass. By Jensen for
$\rho\,\dmu$ and the bound on $-\int m\log w$,
\[
 \int\frac{|\nabla w|^2}{w+\varepsilon}
 =\int(\rho-m)\log(w+\varepsilon)
 \le \log\left(\int\rho w+\varepsilon\right)+h(m)-\log T+1 .
\]
By the semigroup identity and \eqref{cl:return},
$\int\rho w\le\int_0^{2T}\|W_{s/2}\|_2^2\,\dd s
\le 2\int_0^\infty\|W_s\|_2^2\,\dd s<\infty$ uniformly in $T$.
Monotone convergence as $\varepsilon\downarrow0$ proves \eqref{cl:energy}.
\end{proof}

\subsection{The second time integral}
Set
\[
 a_T(s)=
 \begin{cases}
 \int_0^s\chi(\sigma)\,\dd\sigma,&0\le s\le 2T,\\
 (3T/2)(3-s/T)^2,&2T\le s\le 3T,
 \end{cases}
 \qquad
 v=\int_0^{3T}a_T(s)W_s\,\dd s .
\]
The weight $a_T$ is absolutely continuous and vanishes at both
endpoints. Its two branches agree at $2T$, so integration by parts
with its almost everywhere derivative gives
\[
 -\Delta v=w-r,\qquad r=\int_{2T}^{3T}(-a_T'(s))W_s\,\dd s\ge0 .
\]
We have $v>0$ and $|a_T'|^2/a_T=6/T$ on $(2T,3T)$, with
the quotient extended by continuity from this interval at its endpoints.
Cauchy--Schwarz in $s$ followed by conservation of mass gives
\begin{equation}\label{cl:remainder}
 \int v\le CT^2,\qquad
 \int\frac{r^2}{v}\le \int_{2T}^{3T}\frac{|a_T'(s)|^2}{a_T(s)}\,\dd s=6 .
\end{equation}
In this section and the next, $S$ denotes the function $-\Delta v/v$
and $K$ its squared $L^2(v\,\dmu)$ norm. We write
\[
 \begin{gathered}
 U=\nabla\log v,\qquad Y=|U|^2,\qquad B=\Hess\log v,\\
 S=\frac{w-r}{v}=-\tr B-Y,\qquad
 \mathcal A=\int vY^2,\qquad K=\int vS^2 .
 \end{gathered}
\]

\begin{lemma}\label{lem:cl-fourth}
In dimension four one has
\begin{equation}\label{cl:fourth}
 \mathcal A\le 12K\le 3\mathcal E+72 .
\end{equation}
\end{lemma}

\begin{proof}
For fixed $T$ and almost every $x$, let $\mathbb E_x$ denote expectation
under the probability measure $a_T(s)W_s(x)\,\dd s/v(x)$ on $(0,3T)$.
Differentiating gives $U=\mathbb E_x\nabla\log W_s$ and expresses $B$ as the mean
of $\Hess\log W_s$ plus the covariance of $\nabla\log W_s$.
The norm of the covariance is at most its trace, so
\[
 |B|^2\le 2\mathbb E_x\big(|\Hess\log W_s|^2+|\nabla\log W_s|^4\big).
\]
By Jensen's inequality, $\Pp\ge0$, boundedness of $a_T$ for fixed $T$,
and \eqref{ep:moments}--\eqref{ep:rho},
\[
 \int v\big(Y+Y^2+|B|^2+\Pp(U,U)\big)<\infty .
\]
Thus $K<\infty$ and $\int w^2/v\le 2K+12$ by \eqref{cl:remainder}.
In particular, both $L:=\int wY$ and $L_*:=\int vSY$ are finite.
Also $\sqrt{vY}\in W^{1,2}(M)$ since its weak gradient is bounded by
$\sqrt v(|B|+Y/2)$ in norm. By (S), $\int qvY<\infty$, so
$\int v|\Ric(U,U)|<\infty$.

Using $K=\int(w-r)S$, $S=-\diver U-Y$ and $-rS\le r^2/v$, we find
\begin{equation}\label{cl:K}
 K=\int \ip{\nabla w}{U}-L-\int rS
 \le \sqrt{\mathcal E L}-L+6\le\mathcal E/4+6 .
\end{equation}
Here $\int w|U|\le (L\int w)^{1/2}$ allows integration by parts with
distance cutoffs, and $\int|\nabla w||U|\le\sqrt{\mathcal E L}$.

Let $e=U/|U|$ and $\ell=B(e,e)$ where $Y>0$. On the zero set of $U$,
$B=0$ almost everywhere by locality of weak derivatives, so any local
choice of unit vector $e$ suffices there. Integrating
$\diver(vYU)=2vY\ell-vYS$ gives $\int vY\ell=L_*/2$.
The Bochner formula gives
\[
 \Delta(vY)=2v\big(|B|^2+\Ric(U,U)\big)-Y\Delta v
                 +2\ip{U}{\nabla\Delta v}.
\]
In both calculations insert a compactly supported cutoff $\zeta_R$ as
in Section~\ref{sec:endpoint}. Integrate the last term by parts before
letting $R\to\infty$. The boundary terms vanish because
\begin{align*}
 \int (|vYU|+|U\Delta v|)&\le
 \left(\int vY\right)^{1/2}\big(\sqrt{\mathcal A}+\sqrt K\big),\\
 \int|\nabla(vY)|&\le \int|vYU|
  +2\left(\int vY\right)^{1/2}\left(\int v|B|^2\right)^{1/2}.
\end{align*}
Since $\diver U=-S-Y$ and $\Delta v=-vS$, the last two terms in
the Bochner formula contribute $L_*-2(K+L_*)$ in the limit. Hence
\begin{equation}\label{cl:bochner}
 D:=\int v\big(|B|^2+\Ric(U,U)\big)=K+L_*/2 .
\end{equation}

Almost everywhere, $|\nabla\sqrt{vY}|^2=v|Be+Ye/2|^2$.
Thus $\Ric\ge-cqg\ge-qg$ and (S) give
\[
 D\ge \int v\big(|B|^2-|Be|^2-Y\ell-Y^2/4\big) .
\]
Now $|B|^2-|Be|^2$ dominates the squared norm of the restriction to
$e^\perp$, whose trace is $-\ell-S-Y$. By Cauchy--Schwarz in dimension
three and $\int vY\ell=L_*/2$,
\begin{align*}
 D&\ge\int v\left(\frac{(\ell+S+Y)^2}{3}-Y\ell-\frac{Y^2}{4}\right)\\
  &=\mathcal A/12+L_*/2+\frac13\int v(\ell+S)^2 .
\end{align*}
Comparison with \eqref{cl:bochner} and then \eqref{cl:K} proves the lemma.
\end{proof}

\section{An entropy contraction and rigidity}\label{sec:contraction}

We next use $v$ to test the evolution of the source Fisher information.
We keep a finite partition until after the estimate, so none of the
calculations requires a pointwise bound on derivatives of the heat kernel
uniform in its source.

\begin{lemma}\label{lem:cl-source}
For every $T\ge1$,
\begin{equation}\label{cl:source}
 \int w\mathcal F_{2T}\le \frac9{10}\mathcal E+C .
\end{equation}
\end{lemma}

\begin{proof}
Fix $T$ and a finite partition $\pi$. Write $F=F_t^\pi$ and use the
notation of \eqref{src:bounds}, with $\mathbb E$ denoting summation
with weights $u_i$. The unsubscripted $Y$ still denotes $|\nabla\log v|^2$.
Set $C_i=B_i+Y_i g/2$. Since $\mathbb E U_i=0$ and
$\mathbb E B_i=-\mathcal M$, we have
\[
 |\mathbb E C_i|^2=|\mathcal M|^2,\qquad
 \mathbb E|C_i|^2=J+\mathbb E(Y_i\tau_i),\qquad
 \tfrac12\nabla F=\mathbb E\big[(C_i-\mathbb E C_i)U_i\big] .
\]
Indeed $\mathbb E C_i=-\mathcal M+Fg/2$, $\tr\mathcal M=F$ and
$|g|^2=4$. Also $|C_i|^2=|B_i|^2+Y_i(\tr B_i+Y_i)$, and differentiating
$F=\sum_i u_iY_i$ gives the third identity. On $\{F>0\}$,
Cauchy--Schwarz therefore gives
\[
 |\nabla\sqrt F|^2=\frac{|\nabla F|^2}{4F}
 \le \mathbb E|C_i|^2-|\mathbb E C_i|^2
 \le \mathbb E|C_i|^2-F^2/4 .
\]
The resulting bound holds almost everywhere since $\sqrt F$ is the
norm of the smooth tuple $(\sqrt{u_i}U_i)_i$ and its weak gradient
vanishes almost everywhere on $\{F=0\}$. Put $d_0=(1+c)/2\in(c,1)$.
As $Y_i\le|\tau_i|+2|B_i|$, Young's inequality gives
\[
 Y_i\tau_i\le (d_0^{-1}-1)|B_i|^2+
 \big(1+(d_0^{-1}-1)^{-1}\big)\tau_i^2 .
\]
Averaging and using the second identity gives
\begin{equation}\label{cl:variance}
 J\ge d_0\left(|\nabla\sqrt F|^2+F^2/4\right)-C_c\mathbb E\tau_i^2 .
\end{equation}

Fix $\xi\in C_c^\infty((1,2))$ with $\int_1^2\xi^2\,\dd t=1$.
Set $\psi=\xi^2$ and $\eta(t)=T^{-1}\psi(t/T)$. Write
$\overline{f}=\int_T^{2T}\eta(t)f(t)\,\dd t$ for the time average.
All unmarked time integrals below are over $[T,2T]$. Then
\begin{equation}\label{cl:time}
 \int \frac{|\eta'|^2}{\eta}\,\dd t\le C T^{-2},\qquad
 \overline{\int v\mathbb E\tau_i^2}\le CT^{-2}\int v\le C .
\end{equation}
Indeed the quotient, set to zero on $\{\eta=0\}$, is bounded by
$4T^{-3}|\xi'(t/T)|^2$. At each source $x$, \eqref{src:limit} and
\eqref{ep:moments} give $\overline{\mathbb E\tau_i^2}\le
\|\psi\|_\infty T^{-1}\int_T^{2T}N(H_t(x,\cdot))\,\dd t\le CT^{-2}$.
Integrate against $v$ and use \eqref{cl:remainder}.

We justify testing on the whole manifold. Use the distance cutoff
$\zeta=\zeta_R$ of Section~\ref{sec:endpoint}. Estimate
\eqref{src:coercive} with $p=v$ and $\theta=1$ gives
\[
 \int \zeta^4 v(J-cqF)\ge
 d\int\zeta^4v(J+R_4)-C\left(\mathcal A+R^{-4}\int v\right).
\]
Test the equation for $F$ with $\eta\zeta^4v$. The support of $\eta$
is contained in $(T,2T)$, so integration by parts gives
\[
 2\overline{\int\zeta^4v(J+\Ric:\mathcal M)}
 =\int\eta'\!\int \zeta^4 vF\,\dd t
   -\overline{\int\ip{\nabla(\zeta^4v)}{\nabla F}} .
\]
Using \eqref{src:bounds}, $F^2\le R_4$ and Young's inequality,
we bound $|\ip{\nabla(\zeta^4v)}{\nabla F}|$ by
\[
 \varepsilon\zeta^4v(J+R_4)+C_\varepsilon v(\zeta^4Y^2+|\nabla\zeta|^4).
\]
The time derivative term is bounded in absolute value by
$\varepsilon\overline{\int\zeta^4vR_4}+C_\varepsilon T^{-2}\int v$
by \eqref{cl:time}. Since $\Ric:\mathcal M=\Pp:\mathcal M-cqF$ and
$\Pp:\mathcal M\ge0$, taking $\varepsilon<d/2$ gives
\[
 \overline{\int\zeta^4v(J+R_4+\Pp:\mathcal M)}
 \le C\left(\mathcal A+(R^{-4}+T^{-2})\int v\right).
\]
The weighted estimate above now bounds $\overline{\int\zeta^4vqF}$
uniformly in $R\ge1$, since $c>0$. By Fatou,
\[
 \overline{\int v(J+R_4+\Pp:\mathcal M+qF)}<\infty,\qquad
 \mathcal X:=\overline{\int vF^2}<\infty .
\]
We give the details of removing the cutoff with $T$ and $\pi$ fixed.
As $\int v<\infty$, we have $\overline{\int vF}<\infty$.
By \eqref{src:bounds} and Cauchy--Schwarz,
\begin{align*}
 \overline{\int v|\nabla F|}
 &\le \left(\overline{\int vF}\right)^{1/2}
       \left(\overline{\int v(2\sqrt J+\sqrt{R_4})^2}\right)^{1/2}<\infty ,\\
 \overline{\int F|\nabla v|}
 &\le \sqrt{\mathcal X}\left(\int vY\right)^{1/2}<\infty .
\end{align*}
Hence the two boundary terms arising from differentiating $\zeta^4$
are $O_{T,\pi}(R^{-1})$. Moreover $\overline{\int vFY}\le
\sqrt{\mathcal A\mathcal X}$, so $\overline{\int|\nabla v||\nabla F|}$
is finite by \eqref{src:bounds}. Also $\overline{\int |w-r|F}\le
\sqrt{K\mathcal X}$. For the time derivative and the remainder we have
\begin{align*}
 \int |\eta'|\!\int vF\,\dd t
 &\le \sqrt{\mathcal X}\left(\int v\right)^{1/2}
       \left(\int\frac{|\eta'|^2}{\eta}\,\dd t\right)^{1/2}
 \le C\sqrt{\mathcal X},\\
 \overline{\int rF}&\le\sqrt{6\mathcal X}
\end{align*}
by \eqref{cl:remainder} and \eqref{cl:time}. Thus the integrated equation
passes to the limit, and a second integration by parts using
$-\Delta v=w-r$ gives
\[
 \overline{\int\ip{\nabla v}{\nabla F}}
 =\overline{\int(w-r)F} .
\]

By \eqref{cl:variance} and \eqref{cl:time},
$\overline{\int v|\nabla\sqrt F|^2}<\infty$. Together with the bounds
for $\overline{\int vF}$ and $\overline{\int vFY}$, this gives
$\sqrt{vF}\in W^{1,2}(M)$ for almost every $t$ with $\eta(t)>0$.
When we apply (S) to this function, the cross term in the energy is
$\ip{\nabla v}{\nabla F}/2$. Averaging gives
\[
 \overline{\int qvF}\le \overline{\int v|\nabla\sqrt F|^2}
 +\frac14\overline{\int vFY}+\frac12\overline{\int(w-r)F} .
\]
Using this in the integrated equation for $F$ and dropping the
nonnegative term involving $\Pp:\mathcal M$ gives
\begin{align*}
 &(1-c)\overline{\int(w-r)F}
    +2\overline{\int v\big(J-c|\nabla\sqrt F|^2\big)}\\
 &\hspace{30mm}\le \int\eta'\!\int vF\,\dd t
                   +\frac c2\overline{\int vFY}.
\end{align*}
By \eqref{cl:variance}, \eqref{cl:time} and $d_0>c$, the second
term on the left is at least $d_0\mathcal X/2-C$. The preceding
bounds now yield
\[
 (1-c)\overline{\int wF}+\frac{d_0}{2}\mathcal X
 \le\frac c2\sqrt{\mathcal A\mathcal X}+C\sqrt{\mathcal X}+C .
\]
The first term on the left is nonnegative. Dividing by $\sqrt{\mathcal X}$
when $\mathcal X\ge1$ and increasing $C$ to include $\mathcal X<1$ gives
\[
 \sqrt{\mathcal X}\le(c/d_0)\sqrt{\mathcal A}+C\le\sqrt{\mathcal A}+C .
\]
Since $w=vS+r$, \eqref{cl:remainder} and \eqref{cl:fourth} now give
\begin{align*}
 \overline{\int wF}
 &\le (\sqrt K+\sqrt6)\sqrt{\mathcal X}\\
 &\le \sqrt{12}\,K+C\sqrt K+C
 \le \frac9{10}\mathcal E+C .
\end{align*}
Indeed $K\le\mathcal E/4+6$ by \eqref{cl:K}, and
$C\sqrt K\le(9/10-\sqrt{12}/4)\mathcal E+C'$ by Young's inequality,
since $\sqrt{12}/4<9/10$. Finally, with $T$ fixed, refine the
partition. Monotone convergence and \eqref{src:limit} give
\[
 \int w\mathcal F_{2T}\le \overline{\int w\mathcal F_t}
 =\lim_\pi\overline{\int wF_t^\pi}\le \tfrac9{10}\mathcal E+C ,
\]
as $t\le 2T$ on the support of $\eta$. This proves \eqref{cl:source}.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:analytic}]
By \eqref{ep:entropy} and \eqref{ep:moments},
$h_{2T}(x)\le h_T(x)+C$ uniformly in $x$. Consequently
\eqref{src:avg} yields $\int W_T h_{2T}\le\log T+C$.
Apply \eqref{src:mi} at total time $3T$. The initial mutual information
is bounded by $\mi(X_0;X_1)$ by data processing. Hence
\begin{align*}
 h(W_T)&\le h(W_{3T})=\int W_T h_{2T}+\mi(X_T;X_{3T})\\
 &\le\log T+C+\int_0^T\!\int W_s\mathcal F_{3T-s}\,\dd s\\
 &\le\log T+C+\int w\mathcal F_{2T}.
\end{align*}
The last line uses \eqref{src:limit} since $3T-s\ge2T$ and
$\chi(s)=1$ for $0\le s\le T$. Combining \eqref{cl:source} with
\eqref{cl:energy} gives
\[
 h(W_T)-\log T
 \le \frac9{10}\big(h(W_T)-\log T\big)+C .
\]
Thus $h(W_T)\le\log T+C$ for $T\ge1$. Jensen's inequality for
$W_T\,\dmu$ gives $\log\|W_T\|_2^2\ge\int W_T\log W_T=-h(W_T)$.
It follows that $\|W_T\|_2^2\ge C^{-1}/T$, contradicting
\eqref{cl:return} after integration in $T$. This rules out $q>0$
at any point.
\end{proof}

\section*{Acknowledgment of AI assistance}
The author used ChatGPT in preparing and revising this manuscript and takes
responsibility for its mathematical content and references.

\end{document}